\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \pdftrailerid{}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=.94in]{geometry}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Sharp negative null-plane energy under two laboratory energy moments},
  pdfauthor={Lin Tao},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Sharp negative null-plane energy under two laboratory energy
moments}
\author{Lin Tao\\[2pt]
\small Independent Researcher, Shanghai, China\\
\small \texttt{teller.lin@outlook.com}\\
\small ORCID: 0009-0004-1291-515X}
\date{19 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We solve the same constrained negative null-energy problem for a massive
real scalar, a Dirac field restricted to total charge zero, and a physical Proca field in
four-dimensional Minkowski space. The vacuum-normal-ordered null energy
is averaged on one null plane. We bound the first and second moments of
the total laboratory Hamiltonian, without a momentum cutoff in the state
class. Writing \(L=\log[B/(mE)]\), the infimum is
\(-A\sqrt{L+\log L}+O(L^{-1/2})\). The scalar and Dirac coefficients
agree despite their different pair kernels and statistics; the Proca
coefficient is \(\sqrt3\) times as large. For Proca a vacuum-preserving
map transports both the specified form and the total energy spectral
measure to three scalar channels under one joint budget. Smooth
vacuum--pair states match both orders with the full second moment,
including cross terms.
\end{abstract}

\subsection{The constrained problem}\label{the-constrained-problem}

Work in four-dimensional Minkowski spacetime with mass \(m>0\), natural
units, and \(x^\pm=t\pm z\), \(\partial_+=(\partial_t+\partial_z)/2\),
\(y=(x^1,x^2)\). Fix nonnegative \(f\in C_c^\infty(\mathbb R)\) and
\(h\in C_c^\infty(\mathbb R^2)\), each of integral one. The form is \[
 Q=\int dx^+\,d^2y\ f(x^+)h(y):T_{++}:(x^+,0,y).
\] Use the minimally coupled real scalar tensor, symmetric Dirac tensor,
and Proca Hilbert tensor, respectively; the vacuum eigenvalue of the
laboratory Hamiltonian \(H\) is zero. This definition uses the
vacuum-normal-ordered matrix element between the specified smooth
vectors, not an assumption that the restriction of the Wick square maps
the vacuum to a vector.

The admissible pure states are normalized finite Fock-sector
superpositions with smooth compact laboratory momentum wavefunctions, in
the total charge zero sector for Dirac and using smooth physical
polarization sections for Proca. There is no common particle-number
ceiling or common momentum support. Allow \(\langle H\rangle\le E\),
\(\langle H^2\rangle\le B\) on each considered state, and write
\(I_X(E,B)\) for the infimum. The second constraint is the second moment
of the \emph{total} energy, not a variance or single-particle bound. The
vacuum is admissible.

\newpage
\textbf{Theorem.} For each model, fixed \(m,E>0\) and windows as above,
the infimum is finite for every finite \(B\ge0\). As \(B\to\infty\), \[
 \begin{aligned}
 I_X(E,B)&=-\frac{\|f''\|_2\|h\|_2}{\pi}\sqrt{\frac{\rho_X E}{60}}\sqrt{L+\log L}
       +O(L^{-1/2}), \\
 L&=\log[B/(mE)],\qquad
 \rho_X=\begin{cases}1&\text{real scalar or charge-zero Dirac},\\3&\text{physical Proca}.\end{cases}
\end{aligned}
\] At any pair of caps, the Proca infimum equals that for three scalar
channels jointly constrained by their total laboratory \(H_\Sigma\) and
\(H_\Sigma^2\). The factor \(\sqrt3\) versus one scalar is the ratio of
growing asymptotic coefficients, not a finite-budget rescaling identity.
The quantity \(\rho_X\) labels the coefficient, not the number of spin
states. Both growing terms under the square root are resolved; no
bounded term or optimal state is asserted.

Our Fourier convention in the scalar calculation is
\(F(s)=\int f(x)e^{-isx}dx\), \(G(P)=\int h(y)e^{iP\cdot y}dy\); the
Dirac kernel below uses the complex conjugate product, as appropriate to
the creation term. The common longitudinal and transverse coordinates
and normalization do not change. For \(X^\pm=(t\pm z)/\sqrt2\), rescale
the normalized window by \(f_X(X)=\sqrt2 f(\sqrt2 X)\) and the tensor
component by \(T_{X^+X^+}=2T_{++}\), so all measured coefficients double
together.

\subsection{Scalar modes and common shell
measure}\label{scalar-modes-and-common-shell-measure}

For physical longitudinal momentum \(k\) and transverse momentum \(p\),
put \[
 u=(\omega-k)/2>0,\qquad \omega=u+(m^2+|p|^2)/(4u),\qquad |dk|/\omega=du/u.
\] Label a mode by \(i=(u,p)\) with \(di=du\,d^2p\) and
\([a_i,a_j^\dagger]=\delta(i-j)\). In the usual expansion with
coefficient \((2\pi)^{-3/2}(2\omega)^{-1/2}\), absorbing the square root
Jacobian into the change of one-particle basis gives the annihilation
part of the derivative on the plane, \[
 D(x,y)=-i\int di\,\frac{\sqrt u}{\sqrt{2}(2\pi)^{3/2}}e^{-iux+ip\cdot y}a_i.
\] Here \(x=x^+\) and \(H=d\Gamma(\omega)\). With \(j=(v,q)\), \[
 Q=N-A-A^\dagger,\quad N=2\int fh D^\dagger D,\quad
 A=\int di\,dj\ K_{ij}a_i a_j,\qquad
 K_{ij}=\frac{\sqrt{uv}}{2(2\pi)^3}F(u+v)G(p+q).
\] These identities refer to forms. In particular no assertion that the
pair creation term acts on the vacuum as a Hilbert vector is needed.
Extending the positive integral to all space with weights bounded by
their suprema and using Plancherel gives \[
 0\le N\le \|fh\|_\infty d\Gamma(u).
\] This more precise longitudinal weight will matter for the trial
state.

\subsubsection{Exact pair phase space}\label{exact-pair-phase-space}

Set \(S=\omega_i+\omega_j\), \(s=u+v\), \(P=p+q\). At fixed \(u,v,P\),
\[
 S=S_0+\frac{s}{4uv}|p-uP/s|^2,\qquad
 S_0=s+\frac{m^2s}{4uv}+\frac{|P|^2}{4s}\ge2m.
\] Polar integration in the shifted two-dimensional variable therefore
gives for any nonnegative function \(b\) \[
 \int |K|^2 b(S)\,di\,dj=\int d\mu\int_{S_0}^\infty b(S)dS,\quad
 d\mu=\frac{\pi}{(2\pi)^6}\frac{u^2v^2}{s}|F(s)G(P)|^2du\,dv\,d^2P.
\] One may insert any weight in \(u,v,P\) on both sides. The scalar mass
of \(\mu\) is \(C_S=\|f''\|_2^2\|h\|_2^2/(480\pi^2)\) since
\(\int_0^s u^2(s-u)^2du=s^5/30\). Real \(f\) gives the half-line
Plancherel factor \(\pi\) for the second derivative. Both
\(\int s\,d\mu\) and \(\int S_0\,d\mu\) are finite by the displayed
powers at the endpoints and Schwartz decay. Consequently
\(\int \log(S_0/m)d\mu<\infty\). Large opposite transverse momenta at
fixed total transverse momentum give the constant limiting density in
pair energy.

\subsection{Dirac modes and particle-count
control}\label{dirac-modes-and-particle-count-control}

Use signature \((+---)\) and \(c=(2\pi)^{-3}\). Put \[
 F(s,P)=\int f(x)h(y)e^{isx-iP\cdot y}\,dx\,d^2y.
\] Write \(i=(u,p)\), \(j=(v,q)\) for null frequency and transverse
momentum, with spin indices understood in sums and contractions. The
mass shell and delta-normalized CAR measure follow from \[
 u=(\omega-p_z)/2>0,\qquad
 \omega_i=u+\frac{m^2+|p|^2}{4u},\qquad
 d^3\mathbf p=(\omega_i/u)\,du\,d^2p .
\] Absorb the square root Jacobian into the laboratory annihilators to
obtain \(b_i,d_i\) in \(di=du\,d^2p\) with mixed CAR zero. Then
\(H=d\Gamma(\omega)\) on the two species. Set
\(D=(1-\alpha^3)/2=\gamma^0\gamma_+\). The symmetric Belinfante
contraction is
\(\tfrac i2{:}(D\psi)^\dagger\overleftrightarrow\partial_+(D\psi){:}\).

With standard relativistic spinors the projected plane coefficients
after removing \(\sqrt c\) are the columns
\(U_i=Du_{\rm spin}/\sqrt{2u}\) and \(V_i=Dv_{\rm spin}/\sqrt{2u}\).
Indeed the two completeness relations give \[
 U_iU_i^\dagger=V_iV_i^\dagger=D,\qquad
 D(\omega_i+\boldsymbol\alpha\cdot\mathbf p\pm m\gamma^0)D=2uD.
\] Both frames map \(\mathbb C^2\) isometrically onto the same rank-two
range. The coefficient of \(b_i^\dagger d_j^\dagger\) and its spin sum
are therefore \[
 K_{ij}=c\frac{u-v}{2}F(u+v,p+q)U_i^\dagger V_j,\qquad
 \|K_{ij}\|_{\rm HS}^2=\frac{c^2}{2}(u-v)^2|F(u+v,p+q)|^2 .
\] The derivative gives \(i(iv-iu)/2\). The spin trace is two, and the
ordered pair has no exchange factorial. The two number kernels are \[
 N_{e,p}(i,j)=c\frac{u+v}{2} F(u-v,p-q) W_i^\dagger W_j,
 \qquad W_i=U_i\ \text{or}\ \overline{V_i},
\] respectively. Reordering the positron operators cancels the
derivative minus sign and transposes the reversed spin overlap.

\subsubsection{A global number estimate}\label{a-global-number-estimate}

Let \(A_N\) denote both number terms and \(\mathcal N\) the total
particle count. Split \((u+v)/2=\sqrt{uv}+(\sqrt u-\sqrt v)^2/2\). The
first kernel is positive since its form integrates the squared norm of
\(\int \sqrt u\,W_i\xi_i e^{-iux+ip\cdot y}di\) against \(c f(x)h(y)\).
By convolution or Schur its form is at most
\(c\|F\|_1\int u|\xi_i|^2di\). The remainder has absolute matrix norm
bounded by \(c|u-v||F(u-v,p-q)|/2\). Its row and column integrals are
bounded by \(D_0=c\|sF\|_1/2\) on the full half-space. Thus \[
 -D_0\mathcal N\le A_N\le c\|F\|_1 d\Gamma(u)+D_0\mathcal N. \tag{D1}
\] These inequalities follow sector by sector by summing one-body forms.
The lower bound retains a particle-count cost.

\subsubsection{Dirac pair density}\label{dirac-pair-density}

Set \(s=u+v\), \(P=p+q\), \(r=p-uP/s\). The absolute Jacobian for
\((p,q)\mapsto(P,r)\) is one at fixed \(u,v\). For
\(S=\omega_i+\omega_j\), \[
 S=S_0+\frac{s|r|^2}{4uv},\qquad
 S_0=s+\frac{|P|^2}{4s}+\frac{m^2s}{4uv}\ge2m .
\] Angular integration gives \(d^2r=4\pi uv\,dS/s\) for radial
integrands. Thus integration against \(\|K\|_{\rm HS}^2di\,dj\) for
functions of \(u,v,P,S\) becomes integration against \[
 d\mu\,\mathbf1_{S\ge S_0}dS,\qquad
 d\mu=2\pi c^2\frac{uv(u-v)^2}{s}|F(s,P)|^2du\,dv\,d^2P .
\] With \(t=u/s\), the integral \(\int_0^1 t(1-t)(2t-1)^2dt=1/30\) gives
\[
 \int d\mu=\frac{2\pi c^2}{30}\int_{s>0}s^4|F(s,P)|^2ds\,d^2P=C_F=\frac{\|f''\|_2^2\|h\|_2^2}{240\pi^2}=2C_S.
\] The Plancherel factors are \(\pi\) on the positive frequency
half-line for \(f''\) and \((2\pi)^2\) for \(h\). Also
\(\int (s+S_0)d\mu<\infty\) since the \(uv\) factor cancels the endpoint
poles and the remaining powers near \(s=0\) are integrable. In
particular \(\int\log(S_0/m)d\mu<\infty\).

\subsection{The Proca form is exactly three scalar
channels}\label{the-proca-form-is-exactly-three-scalar-channels}

For \(F=dA\) the Hilbert tensor of \(-F^2/4-m^2 A^2/2\) is \[
 T_{\mu\nu}=F_{\mu\rho}F_\nu{}^\rho-\eta_{\mu\nu}F^2/4
 +m^2(A_\mu A_\nu-\eta_{\mu\nu}A^2/2).
\] With signature \((-+++)\) and \(n=\partial_+\), one has \(g_{+-}=-1/2\), \(g^{+-}=-2\). The trace terms vanish upon
contraction with \(n,n\), and every longitudinal metric contraction of
the field strengths contains \(F_{++}=0\). Thus \[
 T_{++}=F_{+1}^2+F_{+2}^2+(m A_+)^2.
\] The laboratory Hamiltonian is the time translation generator.
Equivalently the integrated classical density is half the integral of
\(\sum_i F_{0i}^2+\sum_{i<j} F_{ij}^2+m^2(A_0^2+|\mathbf A|^2)\). The
Proca constraint fixes the time component.

Write \(K=(\omega,p_1,p_2,k)\), \(K^2=-m^2\), \(\omega>0\), and \[
 u=-K\cdot n=(\omega-k)/2>0,\quad
 \omega=u+\frac{m^2+|p|^2}{4u},\quad
 |dk|/\omega=du/u .
\] In these conventions the covector component \(K_+=-u\) and the
positive frequency conjugate to \(x^+\) is \(u\). The annihilation wave
is \(e^{iK\cdot X}\). Use the positive space \(K^\perp\) with the
induced metric, complexified with Hermitian inner product. The
plane-wave normalization is \((2\pi)^{-3/2}(2\omega)^{-1/2}\) in
delta-normalized Cartesian momentum. Indeed the conserved Proca product
on a time slice is \[
 i\int d^3x\sum_{j=1}^3(\overline{A_j} F_{0j}[B]-\overline{F_{0j}[A]} B_j).
\] After the spatial delta function, transversality
\(\mathbf K\cdot\boldsymbol\epsilon=-\omega\epsilon_0\) gives
\(2\omega\bar\epsilon\cdot\epsilon'\) before normalization. Time
translations act with frequency \(\omega\) on every polarization, so
vacuum normal ordering gives \(H=d\Gamma(\omega I_3)\).

Let \(e_a\) be the transverse coordinate vectors. A global real frame is
\[
 r_a=e_a+\frac{p_a}{u}n\quad(a=1,2),\qquad
 r_3=-\frac K m+\frac m u n .
\] Direct contraction gives \(K\cdot r_A=0\),
\(r_A\cdot r_B=\delta_{AB}\), including \(r_3^2=-1+2=1\). This frame is
measurable and smooth even at rest. The endpoint \(u=0\) occurs nowhere
on the massive shell. Large coordinate components near infinity do not
change the intrinsic fiber norm.

For any orthonormal polarization columns \(\epsilon_\lambda(K)\) put
\(O_{A\lambda}=r_A\cdot\epsilon_\lambda\). Then \[
 O_{a\lambda}=\epsilon_{a\lambda}+p_a\epsilon_{+\lambda}/u,\qquad
 O_{3\lambda}=m\epsilon_{+\lambda}/u .
\] In particular \(O\) is unitary (orthogonal for real columns).
Explicitly the polarization sum is
\(\Pi_{\mu\nu}=\eta_{\mu\nu}+K_\mu K_\nu/m^2\), so
\(\Pi_{ab}=\delta_{ab}+p_ap_b/m^2\), \(\Pi_{a+}=-up_a/m^2\),
\(\Pi_{++}=u^2/m^2\). For the rows \(u\epsilon_a+p_a\epsilon_+\) the
excess coefficient of \(u^2p_ap_b/m^2\) is \(1-1-1+1=0\). Their cross
sum with \(m\epsilon_+\) vanishes, and the last row has norm squared
\(u^2\). Thus division by \(u\) removes the common frequency without any
leftover longitudinal factor. In the adapted frame \(O=I\).

\subsubsection{Phases, unequal momenta and second
quantization}\label{phases-unequal-momenta-and-second-quantization}

Suppressing the wave and common normalization, the annihilation columns
of the three fields are \[
 \begin{pmatrix}-i(u\epsilon_1+p_1\epsilon_+)\\-i(u\epsilon_2+p_2\epsilon_+)\\m\epsilon_+\end{pmatrix}
 =-iu U,\qquad U=\operatorname{diag}(1,1,i)O.
\] The creation columns are \(+iu\overline U\). Thus in the adapted
basis \(b_3=i a_3\), \(b_3^\dagger=-i a_3^\dagger\), and the first two
components are unchanged. Both third-row coefficients are real and
positive in that basis. A real classical field is preserved by conjugate
action on negative frequencies.

At distinct momenta \(K,K'\) with frequencies \(u,v\), the polarization
matrices of the ordered creation-annihilation and
annihilation-annihilation products are respectively \[
 uv U(K)^\dagger U(K'),\qquad
 -uv U(K)^T U(K')=-uv O(K)^T\operatorname{diag}(1,1,-1)O(K').
\] The latter has the positive mass contribution. No equal-momentum
completeness identity has been used between different momenta.
Substituting \(b(K)=U(K)a(K)\) factors both products exactly, including
their adjoints.

More precisely the one-particle map \(V\) sends a polarization
wavefunction to \(U(K)\psi(K)\) with the same Cartesian measure,
followed if desired by the unitary coordinate change multiplying by
\(\sqrt{\omega/u}\). In intrinsic terms it takes the three frame
coefficients and multiplies the last by \(i\). It is onto by the inverse
frame expansion. On the physical symmetric Fock space
\(\mathcal U=\Gamma(V)\) acts by tensor powers on each sector, sends
vacuum to vacuum and carries the combinations \(b\) into standard scalar
annihilators. The direct sum of three scalar one-particle spaces gives
the tensor product of three real scalar Fock spaces. Both directions
preserve smooth compact support in smooth frames and finite sector
count. A merely measurable singular helicity chart need not preserve
componentwise smoothness, so smoothness here is that of physical
sections, equivalently components in the displayed global frame or a
smooth rotationless boost frame.

Writing \(H_\Sigma=\sum_A H_A\), we have \[
 \mathcal U H\mathcal U^{-1}=H_\Sigma,\qquad
 \mathcal U H^2\mathcal U^{-1}=H_\Sigma^2
 =\sum_A H_A^2+2\sum_{A<B}H_AH_B .
\] This follows by multiplication by the total sector energy and
functional calculus, with full spectral domains. With \(i=(u,p)\),
\(di=du\,d^2p\), the scalar annihilation parts on the plane are \[
 D_A=-i\int di\,\frac{\sqrt u}{\sqrt2(2\pi)^{3/2}}
 e^{-iux^++ip\cdot y} b_{Ai}.
\] Thus the three fields transform into
\(D_A+D_A^\dagger=\partial_+\phi_A\) in order. Linear smearing on the
plane is legitimate since the squared mode weight is proportional to
\(u\) against Schwartz data. Wick ordering is preserved because there is
no creation-annihilation mixing. Consequently
\(\mathcal U Q\mathcal U^{-1}=\sum_A Q_A\) as sesquilinear forms on the
stated core, by the mode kernels or by taking smooth normally ordered
matrix elements to the plane. The plane Wick square need not send the
vacuum to a Hilbert vector. This is an equivalence for a fixed null
direction and specified observables. It makes no identification of full
Lorentz representations or all stress components.

\subsection{Scalar-channel lower bound, with one shared
budget}\label{scalar-channel-lower-bound-with-one-shared-budget}

The argument applies to \(n=1\) or \(3\) independent scalar channels
with a jointly budgeted Hamiltonian. Let \(Q,N,A\) stand for the sums
over the channels. Choose any energy scale \(R>0\). Write
\(w_i=\omega_i+\omega_i^2/R\), \(W=\langle d\Gamma(w)\rangle\). On each
sector, \[
 H^2=\sum_a\omega_a^2+2\sum_{a<b}\omega_a\omega_b,
 \qquad W\le E+B/R.
\] Only this one-sided implication is used. The trial below checks the
full square independently.

For a normalized vector \(\Psi\), use symmetry within each channel to
insert \(2w_i/(w_i+w_j)\) in the pair expectation. With inner product
linear in its second slot, \[
 \langle A\rangle=\sum_{a=1}^n\int di\ \left\langle
 \int dj\, \overline{M_{ij}}a_{a,j}^\dagger\Psi,\ \sqrt{w_i}a_{a,i}\Psi\right\rangle,
 \qquad M_{ij}=\frac{2\sqrt{w_i}K_{ij}}{w_i+w_j}.
\] Cauchy--Schwarz and the creation norm identity yield \[
 |\langle A\rangle|^2\le W\left[
 2nJ_R+\sum_{a=1}^n\int di\left\|\int dj\,M_{ij}a_{a,j}\Psi\right\|^2\right],
 \qquad J_R=\int\frac{|K|^2}{w_i+w_j}\,di\,dj.
\] Indeed \(\int|M|^2=2J_R\) per channel by exchange. This commutator
term is present with any spectators. The other term is stimulated and is
bounded by \(D_S^2 E\), where \(D_S=\|\,|K|\,\|_{2\to2}/m\) uses the
integral operator with pointwise absolute kernel. In fact \[
 |M_{ij}|/\sqrt{\omega_j}\le |K_{ij}|/\sqrt{w_j\omega_j}\le |K_{ij}|/m.
\] The absolute kernel has bounded row and column integrals by
\(G\in L^1\) and \(\sup_{u>0}\int_0^\infty\sqrt{uv}|F(u+v)|dv<\infty\).
Apply Schur's test to the direct sum of the vector-valued inputs
\(\sqrt{\omega_j}a_{a,j}\Psi\); the block-diagonal norm is the
one-channel norm, and the sum of the energy expectations is bounded by
\(E\). All steps can first be taken with symmetric product cutoffs on
the two labels, then passed to the limit using these bounds and the
finite commutator integral below. A purified mixture uses the same proof
with an extra spectator Hilbert space.

Since \(w_i+w_j\ge S+S^2/(2R)\), \[
 J_R\le\int d\mu\,\log(1+2R/S_0)\le C_S\log(1+R/m).
\] Thus a finite explicit bound valid at every \(R>0\) is \[
 \langle Q\rangle\ge-2\sqrt{(E+B/R)\,[2nC_S\log(1+R/m)+D_S^2 E]}.
\] At large \(B\) take \(R=(B/E)L\). Then \(B/R=E/L\) and the logarithm
is \(L+\log L+o(1)\). This proves the lower side with error
\(O(L^{-1/2})\), uniformly in sector count. The symmetric split retains
the pair denominator \(S\) at leading order.

\subsection{Dirac lower bound: balancing the CAR
legs}\label{dirac-lower-bound-balancing-the-car-legs}

For \(R>0\) take \(w_i=\omega_i-m/2+\omega_i^2/R\) and
\(n=\langle\mathcal N\rangle\). In each sector
\(H^2=(\sum_a\omega_a)^2\ge\sum_a\omega_a^2\), so \[
 \langle d\Gamma(w)\rangle\le X-mn/2,\qquad X=E+B/R .
\] Use inner products linear in the second slot. For the creation
expectation
\(z=\int K_{ij}\langle b_i\Psi,d_j^\dagger\Psi\rangle di\,dj\), now
including spin in the labels, define \[
 Y_i=\int\frac{\sqrt{w_i}K_{ij}}{w_i+w_j}d_j^\dagger\Psi\,dj,\qquad
 Z_j=-\int\frac{\sqrt{w_j}K_{ij}}{w_i+w_j}b_i^\dagger\Psi\,di.
\] Then \(z\) is the direct-sum inner product of
\((\sqrt{w_i}b_i\Psi,\sqrt{w_j}d_j\Psi)\) with \((Y_i,Z_j)\). Indeed
\(\langle d_j\Psi,b_i^\dagger\Psi\rangle=-\langle b_i\Psi,d_j^\dagger\Psi\rangle\).
Each smeared creation has squared norm on a unit vector equal to the
squared coefficient norm minus the squared norm of the adjoint
annihilation on that vector. Consequently \[
 |z|^2\le(X-mn/2)J_R,\qquad
 J_R=\int\frac{\|K_{ij}\|_{\rm HS}^2}{w_i+w_j}di\,dj .
\] There is no stimulated term or extra factor two. One may first
restrict both labels to compact sets containing the state's supports.
The expectation is unchanged and the positive kernel integral only
increases upon removing the restrictions.

Since \(w_i+w_j\ge S-m+S^2/(2R)\), we can bound the integral after
discarding the angular dependence. For \(T=S+S^2/(2R)\),
\(1/(T-m)\le1/T+2m/S^2\) on \(S\ge2m\). Hence \[
 J_R\le C_F[\log(1+R/m)+1]=:J_* .
\] This proves finiteness of the lower bound for fixed budgets using
(D1) and \(n\le E/m\). For large \(R\) use concavity of the square root
to obtain the following bound for \(Q=A_N+A_{
m pair}\), using
\(\sqrt{X-mn/2}\le\sqrt X-mn/(4\sqrt X)\) and \(|\langle A_{
m pair}
angle|\le2|z|\):
\[
 \langle Q\rangle\ge -2\sqrt{XJ_*}
 +n\left(m\sqrt{J_*/X}/2-D_0\right).
\] With \(R=(B/E)L\), the bracket is eventually positive, \(X=E(1+1/L)\)
and \(J_*=C_F(L+\log L+O(1))\). This yields the required lower estimate
including the stated remainder.

\subsection{A common matching witness for all three
models}\label{a-common-matching-witness-for-all-three-models}

Let \(S\) be the true pair energy from the shell calculation. Define
\(\kappa_R(S)=\chi(S/R)\), where \(\chi\) is a fixed smooth function
between zero and one, equal to one below \(1/2\) and zero above one. In
the identical-boson case use the pair amplitude
\(\overline K\kappa_R(S)/S\) in each of the \(n\) channels, with the
factor \(1/\sqrt2\) in the normalized two-particle convention; no
mixed-channel pair is needed. For the electron--positron case use the
ordered amplitude \(-K\kappa_R(S)/S\) with no factorial. Denote the
resulting unnormalized pure pair vector by \(|g_R\rangle\) and write
\(K_{\rm abs}\) for the absolute kernel (spin Hilbert--Schmidt for
Dirac, summed in quadrature over channels for the bosons). Put \[
\begin{gathered}
 J_a^{\rm cut}=\iint K_{\rm abs}^2 \frac{\kappa_R(S)^a}{S}\,di\,dj,\\
 (M,\lambda)=
 \begin{cases}
 (nC_S,\sqrt2)&\text{identical bosons},\\
 (C_F,1)&\text{ordered Dirac pair}.
 \end{cases}
\end{gathered}
\] The relative shell density gives \(J_a^{\rm cut}=M\log(R/m)+O(1)\)
for \(a=1,2\): the radial integral is between \([\log(R/(2S_0))]_+\) and
\([\log(R/S_0)]_+\) and the fixed measures have finite logarithmic
moments. Smoothness and compact support hold in the laboratory momentum,
since \(S\le R\) implies both individual energies are bounded and the
mass is positive. In the Proca case use the physical inverse mode map;
it preserves compact smooth sections and the relative phase in the third
channel.

The norm of \(|g_R\rangle\) is squared at most \(M/(2m)\) since
\(S_0\ge2m\). The true energy identities are \[
 \langle g_R,Hg_R\rangle=J_2^{\rm cut},\qquad
 \langle g_R,H^2g_R\rangle=\iint K_{\rm abs}^2\kappa_R(S)^2\,di\,dj\le MR .
\] The last identity uses \(S^2=(\omega_i+\omega_j)^2\) including both
legs' cross term. The number-form contribution of \(|g_R\rangle\) is
uniformly bounded in magnitude: the \(\mathrm d\Gamma(u)\) control gives
the integral of \(s/S_0\le1\) against the applicable finite shell
measure. The Dirac remainder additionally costs at most
\(2D_0\|g_R\|^2\). By construction the vacuum--pair matrix element of
the observable is \(-\lambda J_1^{\rm cut}\), with the two identical
contractions for a real scalar and the ordered pair contraction for the
Dirac field.

Set \(R=(B/E)L/2\) and \(t=\sqrt{E/J_2^{\rm cut}}\). The vector
\(\Psi_R=\sqrt{1-t^2\|g_R\|^2}\,|0\rangle+t|g_R\rangle\) is normalized
for large \(B\). Its mean energy is exactly \(E\) and
\(\langle H^2\rangle\le EMR/J_2^{\rm cut}\le B\) eventually: the
right-hand bound divided by \(B\) tends to \(1/2\). The energy sublevel
is a tool for the trial vectors, not a restriction in the theorem.
Combining the vacuum--pair and bounded number terms gives \[
 \langle Q\rangle_{\Psi_R}
 =-2\lambda\sqrt{EM}\sqrt{L+\log L}+O(L^{-1/2}).
\] The normalization factor contributes an error of order \(L^{-1/2}\);
the diagonal number contribution is \(O(L^{-1})\). Since \(C_F=2C_S\),
both the single scalar and Dirac yield the same coefficient, whereas the
jointly budgeted three-channel Proca vector gains exactly \(\sqrt3\) in
the growing coefficient.

\subsection{Prior work and scope}\label{prior-work-and-scope}

Fewster and Roman
\href{https://arxiv.org/abs/gr-qc/0209036}{gr-qc/0209036}, Section II,
construct unbounded massless null-geodesic averages. Fliss and Freivogel
\href{https://arxiv.org/abs/2108.06068}{2108.06068}, Sections 2.1--2.2,
analyze transverse light-sheet smearing and the ultraviolet sensitivity
that persists with squeezed states. Fliss, Freivogel and Kontou
\href{https://arxiv.org/abs/2111.05772}{2111.05772}, Section III B,
instead add a second null average. Neither a hard transverse cutoff nor
a second null average is equivalent to the total \(\langle H^2\rangle\)
constraint used here. Fliss and Rolph
\href{https://doi.org/10.1007/JHEP09(2026)273}{JHEP 09 (2026) 273},
Sections 4--5, derive higher-dimensional QNEIs localized in the two
null coordinates and integrated over the transverse space. The
compact transverse window in our problem is fixed, and the dependence
on the laboratory energy caps is part of the lower envelope.

Fragoso and Guo \href{https://arxiv.org/pdf/2405.10228v2}{2405.10228v2},
Eqs. (3)--(5), (20)--(24) and Sec.~3.1, give the projected Dirac stress, a divergent
candidate single-null bound and a double-null estimate. A divergent
formal bound does not establish a constrained infimum. Fewster and
Mistry \href{https://arxiv.org/abs/gr-qc/0307098}{gr-qc/0307098} treat
the timelike problem; absolute signs and both CAR legs here follow
directly from the null phases. Dzimida-Chmielewska and Przeszowski
\href{https://doi.org/10.1007/s00601-017-1277-3}{DOI:10.1007/s00601-017-1277-3},
Section 2, Eqs. (6)--(8), (11)--(14), give three positive light-front
Proca modes and the null-adapted structure. The result here is the exact
finite-budget comparison for the specified Hilbert Wick form and sharp
matched asymptotic across spins, not the discovery of the underlying
null mode decomposition. Fewster and Pfenning
\href{https://arxiv.org/abs/gr-qc/0303106}{gr-qc/0303106} treat timelike
spin-one sampling.

All claims keep the mass positive and fixed and concern the stated
smooth finite-sector form domain. No claim is made about a uniform
massless limit, the full local field algebras being equivalent,
arbitrary Hadamard states, form closure in infinite-sector states,
interactions, or publication priority.

\subsection*{Declarations}
\textbf{Funding.} This research received no external funding.

\textbf{Conflicts of interest.} The author declares no conflicts of interest.

\textbf{Data and code availability.} No datasets or numerical code were used.
The derivations are included in the manuscript.

\textbf{Use of AI.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}